\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{tikz}
\usetikzlibrary{svg.path}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,pdftitle={An FPTAS for the Critical Ising Model}}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2em,itemsep=0.2em,topsep=0.35em}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\toolicon}[2]{%
  \raisebox{-.56ex}{\resizebox{!}{2.65ex}{%
    \begin{tikzpicture}[xscale=.1,yscale=-.1]
      \fill[#1] svg {#2};
    \end{tikzpicture}}}%
}
\newcommand{\openAIicon}{\toolicon{black}{M508.749 317.399C516.777 287.314 508.991 253.884 485.389 230.282C461.788 206.681 428.36 198.895 398.273 206.923C376.231 184.928 343.39 174.956 311.148 183.596C278.906 192.234 255.45 217.292 247.36 247.361C217.291 255.451 192.233 278.91 183.595 311.149C174.957 343.391 184.927 376.232 206.924 398.274C198.896 428.359 206.683 461.789 230.284 485.391C253.885 508.992 287.313 516.779 317.401 508.75C339.442 530.745 372.286 540.717 404.525 532.079C436.767 523.441 460.223 498.384 468.313 468.315C498.383 460.224 523.44 436.766 532.078 404.526C540.716 372.285 530.747 339.443 508.749 317.402V317.399ZM470.899 244.776C486.892 260.77 493.488 282.601 490.687 303.412L415.577 260.046C412.411 258.218 408.509 258.218 405.345 260.046L317.401 310.82V277.526C317.401 275.191 318.652 273.005 320.676 271.837L387.644 233.174C414.178 218.353 448.346 222.223 470.901 244.776H470.899ZM357.837 311.144L398.275 334.491V381.185L357.837 404.532L317.398 381.185V334.491L357.837 311.144ZM264.776 269.693C265.207 239.305 285.644 211.649 316.453 203.393C338.3 197.54 360.505 202.744 377.127 215.573L302.014 258.937C298.848 260.764 296.898 264.144 296.898 267.798V369.346L268.065 352.699C266.043 351.531 264.776 349.353 264.776 347.017V269.691V269.693ZM203.391 316.454C209.244 294.608 224.854 277.978 244.276 269.999V356.73C244.276 360.384 246.226 363.763 249.392 365.591L337.337 416.365L308.503 433.013C306.481 434.181 303.961 434.188 301.939 433.02L234.971 394.357C208.868 378.789 195.138 347.261 203.391 316.454ZM244.775 470.9C228.781 454.906 222.186 433.075 224.986 412.264L300.096 455.63C303.263 457.457 307.164 457.457 310.328 455.63L398.273 404.856V438.149C398.273 440.485 397.022 442.671 394.997 443.839L328.029 482.502C301.495 497.322 267.327 493.452 244.772 470.9H244.775ZM450.897 445.982C450.466 476.371 430.029 504.027 399.22 512.283C377.373 518.136 355.168 512.932 338.547 500.102L413.659 456.738C416.826 454.911 418.775 451.532 418.775 447.877V346.329L447.609 362.977C449.631 364.145 450.897 366.323 450.897 368.659V445.985V445.982ZM512.282 399.221C506.429 421.068 490.819 437.697 471.397 445.676V358.946C471.397 355.292 469.448 351.912 466.281 350.085L378.336 299.311L407.17 282.663C409.192 281.495 411.712 281.487 413.734 282.655L480.702 321.318C506.805 336.887 520.536 368.415 512.282 399.221Z}}
\newcommand{\toolmarks}{\small\sffamily\openAIicon\;GPT}
\fancypagestyle{opening}{%
  \fancyhf{}%
  \fancyfoot[C]{\toolmarks}%
  \fancyfoot[R]{\small\thepage}%
}
\begin{document}
\setlength{\abovedisplayskip}{.63em plus .2em minus .1em}
\setlength{\belowdisplayskip}{.63em plus .2em minus .1em}
\setlength{\abovedisplayshortskip}{.15em plus .1em}
\setlength{\belowdisplayshortskip}{.45em plus .1em minus .1em}
\thispagestyle{opening}

\newcommand{\slot}[1]{\mathbf e_{#1}}

\begin{center}
 {\LARGE\bfseries An FPTAS for the Critical Ising Model\par}
\end{center}

\begin{abstract}
We give an FPTAS for the zero-field Ising partition function throughout the closed tree uniqueness interval. For fixed relative error, it uses $O(n^{64})$ bit operations after a linear input scan, even when the maximum degree grows with $n$. On graphs of maximum degree at most $\Delta\ge 3$, each edge may independently have any rational weight in $\left[\frac{\Delta-2}{\Delta},\frac{\Delta}{\Delta-2}\right]$ for equal spins and weight one otherwise. Edges at opposite thresholds may occur together.
\end{abstract}

\section{Introduction}\label{sec:intro}

At the tree uniqueness threshold, correlations with individual descendants decay just fast enough to balance the growth of the tree. Can one still approximate the partition function deterministically in polynomial time? For the zero-field Ising model we give an FPTAS at both thresholds, even when the maximum degree grows with the graph.

Let $G=(V,E)$ be a simple graph with $n\ge1$ vertices, $m$ edges and maximum degree at most an integer $\Delta\ge3$. For edge weights $\beta=(\beta_e)_{e\in E}$, each edge $e$ contributes $\beta_e$ if its endpoints have the same spin and one otherwise. The partition function is
\[
 Z_G(\beta)=\sum_{\sigma\in\{\pm1\}^V}
       \prod_{\substack{xy\in E\\\sigma_x=\sigma_y}}\beta_{xy}.
\]
In this convention the two uniqueness thresholds for a common weight on the infinite $\Delta$-regular tree are $\frac{1}{\beta_c}$ and $\beta_c$, where $\beta_c=\frac{\Delta}{\Delta-2}$.

\begin{theorem}\label{thm:main}
Suppose that every edge has a rational weight satisfying
\[
 \frac{\Delta-2}{\Delta}\le\beta_e\le\frac{\Delta}{\Delta-2}.
\]
For rational $0<\eps<1$, a deterministic algorithm returns $\wh Z$ with
$|\wh Z-Z_G(\beta)|\le\eps Z_G(\beta)$. After a linear scan of the input, it uses $O((n/\eps)^{64})$ bit operations, or $O(n^{64})$ for fixed $\eps$.
\end{theorem}

The scan shortens the binary encodings of the rational inputs. Section~\ref{sec:cost} gives the rounding argument and the bit costs.

\paragraph{Beyond Theorem~\ref{thm:main}.}
For Ising, a more detailed analysis of a variant of our algorithm reduces the exponent from~$64$ to below~$10$. The variant groups edge insertions by vertex and evaluates path sums in batches. We omit the details here.

For the hard-core model with fixed maximum degree, Theorem~1 of \href{https://github.com/KeShih/critical-counting/blob/603f3a32e8bae45ff4e1b407079d0dbbffd6fb1e/paper/hard-core.pdf}{\emph{A QPTAS for the critical Hard-Core Model}} gives a deterministic quasipolynomial-time approximation scheme up to and including the tree uniqueness threshold. Is there an FPTAS at the threshold?

\paragraph{Counting at criticality.}
For a common weight at either endpoint, Chen, Chen, Yin and Zhang~\cite[Theorem~6.5]{CCYZ} gave a deterministic algorithm with running time $\exp(O(n^{2/3}\log^2(n/\eps)))$. They discuss the polynomial-time question both with and without a degree bound~\cite[Section~7]{CCYZ}. Miao~\cite[Section~7]{M} asked for an FPTAS at the ferromagnetic endpoint for fixed $\Delta$, and proposed an exponent independent of $\Delta$ as a stronger goal. Theorem~\ref{thm:main} achieves this goal throughout the closed interval, even for mixed signs.

The antiferromagnetic endpoint is sharp. For fixed $\Delta$ and fixed $0<\beta<1/\beta_c$, Galanis, \v{S}tefankovi\v{c} and Vigoda~\cite{GSV} and, independently, Sly and Sun~\cite{SlySun} ruled out a fully polynomial-time randomized approximation scheme (FPRAS) for the homogeneous model on graphs of maximum degree at most $\Delta$ unless $\mathrm{RP}=\mathrm{NP}$. On the ferromagnetic side, Jerrum and Sinclair~\cite{JS} gave an FPRAS at all temperatures.

\paragraph{Deterministic counting inside the interval.}
For $0<\delta<1$ write $b_\delta=(\Delta-\delta)/(\Delta-2+\delta)$. For fixed $\Delta$ and $\delta$, Zhang, Liang and Bai~\cite[Theorems~1 and~3]{ZLB} used correlation decay for edge weights in $[1/b_\delta,b_\delta]$. For fixed $\Delta$ and a common weight a fixed positive distance inside the interval, Liu, Sinclair and Srivastava~\cite[Corollary~3]{LSS} obtained an FPTAS via zero-freeness. Yin and Zhang~\cite[Theorem~1]{YZ} gave an FPTAS for a common weight in $[1/b_\delta,b_\delta]$ with an exponent that depends only on $\delta$. Theorem~\ref{thm:main} allows $\delta=0$.

\paragraph{Sampling and influence.}
Randall and Wilson~\cite{RW} gave a polynomial-time sampler for ferromagnetic Ising. At either critical point, Chen, Chen, Yin and Zhang~\cite[Theorem~1.2]{CCYZ} proved polynomial mixing of Glauber dynamics for homogeneous interactions. Prodromidis and Sly~\cite[Theorem~1.1]{PS} independently treated regular ferromagnets. On random regular graphs at the ferromagnetic threshold, they proved an $\Omega(\sqrt n)$ lower bound on the mixing time with high probability when each site updates at rate one~\cite[Corollary~1.3]{PS26}.

Miao~\cite[Theorem~1.1]{M} used a representation by even subgraphs to sample without running single-site dynamics. For a common weight $1<\beta\le\beta_c$, the resulting approximate sampler has near-linear expected work.

The total influence of a spin measures how much conditioning on that spin changes the other marginals. Bencs et al.~\cite[Theorem~10]{BGJ} bounded this quantity at criticality for homogeneous interactions of either sign on connected regular graphs. Pei~\cite[Theorem~1.1]{Pei} obtained a degree-independent bound for inhomogeneous ferromagnets.

\paragraph{Why criticality matters.}
In zero field the absolute influence between two spins equals the magnitude of their correlation. Put $d=\Delta-1$. On a finite $d$-ary tree with free boundary, a child agrees with its parent with probability $\beta/(1+\beta)$. At either threshold the resulting edge correlation has magnitude $|(\beta-1)/(\beta+1)|=1/d$. The correlations multiply along paths, so each of the $d^h$ vertices at depth $h$ has correlation of magnitude $d^{-h}$ with the root. The sum of these magnitudes is one at every depth. A bound that simply adds the absolute contributions from a level therefore gives no decay.

\paragraph{Proof outline.}
Inserting an edge changes the partition function by a factor determined by the correlation of its endpoints. We scan the edges at one endpoint using an adaptation of Miao's walk normalization~\cite[Proposition~4.1 and equation~(13)]{M}. At each edge still present we delete it and either pass to the next edge or cross to the other endpoint to begin a new scan. The recursion thus traces a walk that may be long at criticality.

How can we afford to follow long walks? Many walks reach the same vertex with different sets of deleted edges. We keep correlations with the endpoints of deleted edges in a single vector (Section~\ref{sec:scan}). We represent this vector as an average of ordered lists. Each list reports its first item whose label is in the deletion set, so we can use it for all histories at once.

Clearing the denominator in the recursion leaves one copy of the unknown vector on the right. We substitute one list for this vector in each round and choose the next list by a greedy rule adapted from Yin and Zhang~\cite{YZ}. Averaging the inputs to the rounds cancels the intermediate lists, leaving a small mean square residual (Section~\ref{sec:lists}).

For ferromagnets, dividing by the denominator can only reduce a local error. With mixed signs it can amplify the error. We arrange the incident edges in a circle. Pairing each scan order with its reverse limits the number of revisits. Averaging the starting position controls amplification. To turn a mean square estimate into an error bound for the original query, we stop expanding the error once the accumulated residual reaches one (Sections~\ref{sec:prop} and~\ref{sec:moment}). This lets us use the same accuracy for every edge and multiply the resulting ratios directly (Section~\ref{sec:cost}).

\paragraph{Formalization.}
A \href{https://github.com/KeShih/critical-counting/blob/773238fe4edee117bda72a99f3db522bce01f7f0/lean/CriticalCounting/Walks/Cost/IsingPoly.lean\#L553-L559}{Lean~4 formalization} verifies the relative error and polynomial bit cost of a fixed-degree algorithm for the normalized model. For the degree-independent algorithm, the \href{https://github.com/KeShih/critical-counting/blob/75550a80a20cea7ebcff35ef3afc2e67ff969966/lean/CheckThreshold.lean}{Lean checks} cover edge insertion, correlation comparison, a moment bound under local hypotheses and a bit bound given operation counts. The formalization of the degree-independent algorithm is partial.

\section{A recursion with one unknown vector}\label{sec:scan}

Recall that $d=\Delta-1$ and put $t_e=(\beta_e-1)/(\beta_e+1)$. The hypothesis of Theorem~\ref{thm:main} is equivalent to $|t_e|\le1/d$. On a spanning subgraph $D$ we restrict $\beta$ and $t$ to $E(D)$. For independent uniform spins, define the normalized partition function
\[
 \mathcal Z_D(t)=\E_\sigma\prod_{xy\in E(D)}(1+t_{xy}\sigma_x\sigma_y).
\]
Under the distribution proportional to this product, write~$C_D(v,z)=\E_D[\sigma_v\sigma_z]$ for the spin correlation. An edge~$e=vz$ has Ising weight~$(1+\beta_e)(1+t_e\sigma_v\sigma_z)/2$. Thus for~$e$ outside~$D$ we have
\begin{equation}\label{eq:insert}
 \frac{\mathcal Z_{D+e}(t)}{\mathcal Z_D(t)}=1+t_e C_D(v,z)\,,
 \qquad
 Z_G(\beta)=2^{n-m}\mathcal Z_G(t)\prod_{xy\in E}(1+\beta_{xy})\,.
\end{equation}
Shao and Shi~\cite[Section~3]{SS} use the edge-deletion ratio~$Z_D(\beta)/Z_{D+e}(\beta)$. Our normalized insertion ratio is its reciprocal times~$2/(1+\beta_e)$. Starting from~$\mathcal Z_\varnothing(t)=1$, we can recover~$\mathcal Z_G(t)$ by computing~$C_D(v,z)$ just before inserting each edge~$e=vz$.

\paragraph{Deleting an incident edge.}
If~$v$ is isolated in~$D$, then~$C_D(v,z)=0$ for~$z\ne v$. Otherwise choose an edge~$f=vy$ in~$D$. Restoring~$f$ to~$D-f$ multiplies each weight by~$1+t_f\sigma_v\sigma_y$. The mean of this factor in~$D-f$ is~$1+t_f C_{D-f}(v,y)$. Its product with~$\sigma_v\sigma_z$ is~$\sigma_v\sigma_z+t_f\sigma_y\sigma_z$, since~$\sigma_v^2=1$. Thus for every vertex~$z$ we have
\begin{equation}\label{eq:del}
 (1+p)C_D(v,z)=C_{D-f}(v,z)+t_f C_{D-f}(y,z)\,,
 \qquad p=t_f C_{D-f}(v,y)\,.
\end{equation}
The two terms on the right correspond to staying at~$v$ and crossing to~$y$. Both require a correlation with~$z$. The denominator~$1+p$ requires one more correlation, with~$y$. By including~$y$ among the targets at~$v$, we obtain~$C_{D-f}(v,y)$ and~$C_{D-f}(v,z)$ in the same recursive call.

\paragraph{Slots and queries.}
In~$D-f$, the targets~$z$ and~$y$ are the far ends of the missing edges~$e$ and~$f$. As the recursion proceeds, several missing edges may share an endpoint. We keep a separate coordinate for each edge end so that restoring one edge leaves the other targets available.

Each edge has a distinct label and a \emph{slot} at each end bearing that label. Add dummy slots with distinct private labels to give each vertex $\Delta$ slots, for a total of $N=n\Delta$. A set $S$ of \emph{frozen} labels contains all dummy labels. The graph $D$ consists of the edges whose labels are outside $S$.

At vertex $v$ mark a nonempty set $P$ of its slots with frozen labels, and let $k=\Delta-|P|\ge1$. A slot anywhere in the graph is \emph{visible} if its label is frozen and the slot itself is unmarked. With $z_g$ the vertex of slot $g$, set
\begin{equation}\label{eq:F}
 F(v,P,S)_g=
 \begin{cases}
 C_D(v,z_g)/k & \text{if $g$ is visible},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
To insert~$e=vz$, freeze all labels outside~$D$ and mark only the slot of~$e$ at~$v$. Then~$k=d$ and the opposite slot~$b$ at~$z$ is visible. Since~$F_b=C_D(v,z)/d$, the insertion ratio in~\eqref{eq:insert} is~$1+d t_e F_b$.

\paragraph{Scanning one slot.}
We adapt the port construction and walk normalization of Miao~\cite[Proposition~4.1 and equation~(13)]{M}. That algorithm repeatedly removes vertices of degree zero or one, then replaces each vertex of the $2$-core by a path of ports. Along the path, the weight of a continuation is proportional to the number of exits still ahead. We use this rule directly on the slots of $v$. With $k$ slots left, the next slot accounts for one of the $k$ choices.

\begin{samepage}
Choose an unmarked slot~$j$ at~$v$ with label~$f$. Both branches freeze~$f$. Write~$S'=S\cup\{f\}$ and~$P'=P\cup\{j\}$.
\begin{itemize}[leftmargin=1.5em,itemsep=.2em,topsep=.3em]
\item \emph{Pass.} With probability $(k-1)/k$, stay at $v$ and mark $j$. The child is $L=F(v,P',S')$. When $k=1$ omit this branch and all terms involving $L$.
\item \emph{Take.} With probability $1/k$, select $j$. If $f$ was already frozen, stop and return the unit vector $\slot j$. Otherwise cross $f=vy$ and mark only its opposite slot $h$. The child is $R=F(y,\{h\},S')$.
\end{itemize}
\end{samepage}
The algorithm evaluates all these averages deterministically.

If $f$ was frozen and $k>1$, the pass loses only the visible slot $j$ and changes the scale from $1/k$ to $1/(k-1)$. Since $C_D(v,v)=1$, this gives $F=((k-1)L+\slot j)/k$. This formula also holds for $k=1$ with the pass term omitted, since $v$ is then isolated.

Now suppose~$f=vy$ was present. For~$k>1$ the pass child marks~$j$ and exposes the opposite slot~$h$ at~$y$. Since~$L_h=C_{D-f}(v,y)/(k-1)$, we can read off~$p=(k-1)t_f L_h$ in~\eqref{eq:del}. The take child marks~$h$ and exposes all the slots in~$P'$. Both children retain every slot visible to the parent.

Write $\pi_A$ for the map that sets the coordinates in $A$ to zero. After removing the extra slots and dividing~\eqref{eq:del} by $k$, we get
\[
 (1+p)F=\frac{k-1}{k}\pi_{\{h\}}L+\frac1k\,d t_f\pi_{P'}R.
\]
Here the factor $d$ comes from the normalization of $R$ at a vertex with one marked slot. When $k=1$, deleting $f$ isolates $v$ and no old visible slot is at $v$. Then $p=0$ and the term involving $L$ vanishes.

Moving $pF$ to the right gives $F=\Phi(F)$, where
\begin{equation}\label{eq:map}
 \Phi(Y)=\frac{k-1}{k}\bigl(\pi_{\{h\}}L-k t_f L_hY\bigr)
             +\frac1k\,d t_f\,\pi_{P'}R .
\end{equation}
For a frozen $f$ set $p=0$ and $\Phi(Y)=((k-1)L+\slot j)/k$.

\begin{samepage}
\begin{lemma}\label{lem:scan}
For every vector $Y$,
\begin{equation}\label{eq:residual}
 Y-\Phi(Y)=(1+p)(Y-F).
\end{equation}
If~$\norm Y_1\le1$, perturbing the children by~$\ell^1$ errors~$\eta_L,\eta_R$ changes~$\Phi(Y)$ by at most~$((k-1)\eta_L+\eta_R)/k$, with~$\eta_R=0$ on a stop. Moreover~$\norm F_1\le1$.
\end{lemma}
\end{samepage}

\begin{proof}
Since $\Phi(Y)=\Phi(0)-pY$ and $\Phi(F)=F$, subtraction gives~\eqref{eq:residual}. For fixed $Y$ in the unit ball the pass in~\eqref{eq:map} replaces $\slot h$ by $-k t_fY$ and leaves the other unit vectors unchanged. The take projects and scales by $d t_f$. Neither operation increases the $\ell^1$ norm, because
\[
 k|t_f|\le d|t_f|\le1.
\]
Averaging gives the error bound. For a frozen label only the pass can introduce an error.

A pass decreases $k$ and a crossing deletes a new edge, so we may assume inductively that the children have norm at most one. For an unfrozen edge and $k>1$, the pass in $\Phi(0)$ discards the coordinate $h$ that determines $p$. Thus
\[
 (1+p)\norm F_1=\norm{\Phi(0)}_1
 \le 1-\frac{k-1}{k}|L_h|\le 1-|p|.
\]
For a frozen label or $k=1$, $\Phi(0)$ has norm at most one and $p=0$. Since $|p|\le1/d$, this proves $\norm F_1\le1$.
\end{proof}

\section{One table for many deletion histories}\label{sec:lists}

Two branches of the recursion may reach the same vertex with the same marks and different frozen sets. We store one function of the frozen set at each scan position and represent it by an average of lists.

\paragraph{A walk and its stopping rule.}
Fix a root query. A \emph{visit} begins with one marked slot, initially the root slot and thereafter the incoming slot of a crossing. For each possible incoming slot fix a cyclic order of the other $d$ slots, independently of $S$. At each visit make two fresh, independent choices.
\begin{enumerate}
\item Select a departure slot uniformly among the $d$ slots.
\item Cut the circle uniformly between consecutive slots. Read in either direction with equal probability, so the two orders at each cut are exact reversals.
\end{enumerate}
Scan through the departure slot, freezing each label as it is scanned. Conditional on reaching a position with $k$ slots left, the departure is uniform among those $k$ slots. This gives exactly the pass and take probabilities of Section~\ref{sec:scan}.

Miao's exploration~\cite[Section~4.2]{M} stops at the first repeated directed edge unless killed earlier. Our recursion stops when the departure label was already frozen. Even an edge we passed without crossing can cause such a stop. For computing averages we continue across every real departure, even after this first stop, and end the walk at a dummy departure or after $T$ visits. The entire walk can be generated without testing the frozen set. Its prefix through the first stop describes the recursion. We replace a child beyond visit $T$ by zero.

\paragraph{The table.}
A scan is indexed by $\alpha$, consisting of the visit number, the incoming slot, the cut, the direction and the current position. These determine $v,P,j$ in the recursion. There are at most $2TNd^2$ entries. The frozen set is an argument of the function stored at $\alpha$.

\subsection{Lists and their two operations}

A list consists of pairs $(g,s)$, with $g$ a slot and $s\in\{1,-1\}$. On input $S$ it returns $s\slot g$ at the first pair whose label belongs to $S$. It returns zero if there is no such pair. For example, $((a,+1),(b,-1),(c,+1))$ returns $-\slot b$ when only the last two labels are frozen. Freezing the first as well changes the answer to $\slot a$.

A list omits the slots in $P$. We keep only the first occurrence of each label, since a later occurrence can never be the first hit. Thus each list has length at most $N$. A mixture of lists has pointwise $\ell^1$ norm at most one. To multiply a suffix by $c\in[-1,1]$, keep the suffix with weight $|c|$, reversing its signs if $c<0$, and drop it with the remaining weight. The prefix is always retained.

Fill the table in decreasing order of visit number and, within a visit, in decreasing order of position. Each completed entry stores the mean of $M$ lists. A pass uses the next position. For a real departure take the average over the $2d$ orders at the next visit, starting at the opposite slot. This child is used only on sets $S$ where the departure label is still unfrozen. Beyond the cutoff use the empty list, which represents zero. Denote the resulting version of $\Phi$ by $\wh\Phi$. For each $S$ this map is affine in its argument. Its children are evaluated at $S\cup\{f\}$, while its input is evaluated at $S$. 

\begin{lemma}\label{lem:lists}
For an input list $x$, the following operations give $O(dM)$ candidates with mean $\wh\Phi(x)$ on every frozen set containing the labels of $P$.
\begin{enumerate}
\item \emph{Pass.} With weight $(k-1)/k$, use a list from the pass child. If it contains $(h,s)$, keep the prefix through that pair and replace the rest by $-s k t_f$ times $x$. Otherwise keep the list unchanged. A dummy has no opposite slot.
\item \emph{Take.} With weight $1/k$, start with $(j,+1)$. For a real edge, append a list from the take child cut just before its first slot in $P'$, multiplying the appended part by $d t_f$. If no such slot occurs, append the whole scaled list.
\end{enumerate}
In each operation use the weights of the child mixture and discard repeated labels after concatenation.
\end{lemma}

\begin{proof}
A child is evaluated on $S'=S\cup\{f\}$. Its list in the first branch omits $j$, so the only place where adding $f$ can change a first hit is $h$. If the list reaches $h$, the child stops there. When $f\in S$ the parent also stops there, as required by the frozen rule. When $f\notin S$ the parent skips $h$ and reads the new suffix. This replaces $s\slot h$ by $-s k t_f x(S)$ as in~\eqref{eq:map}.

The second branch returns $\slot j$ if $f\in S$. Otherwise the child omits $h$, and every slot of $P'$ is frozen in the child. Reaching such a slot must give zero after the projection. Cutting immediately before it has this effect. The cut tests the \emph{slot} itself, since the opposite end of an edge can remain visible.

Both rules exclude the marked slots of the parent. Each child list produces at most two candidates, and only the crossing branch averages over $2d$ new orders.
\end{proof}

\subsection{Choosing one list per round}\label{sec:greedy}

With the children fixed, we want a short average $Y$ for which $Y-\wh\Phi(Y)$ is small. Yin and Zhang~\cite[Algorithm~1 and Proposition~4]{YZ} approximate a fixed weighted sum by greedily choosing one signed function or zero per round. Their squared-norm argument in scalar $L^2$ extends to vector-valued functions. Here each list determines the target for the next round.

The error at an entry matters only for histories that reach it. We weight these histories by their probability in the entire walk, including its continuation past a frozen real departure. At any scan $\alpha$, define
\[
 \langle u,v\rangle_\alpha
    =\E\left[\one_{\{\text{reach }\alpha\}}\,u(S)\cdot v(S)\right],
 \qquad q_\alpha=\Prob(\text{reach }\alpha),
\]
where $S$ is the frozen set just before this scan. This is the usual inner product on functions of the histories of positive probability at $\alpha$. Every list $x$ has $\norm x_\alpha^2\le q_\alpha$. Unreachable entries can store empty lists.

Start with the empty list $x_0$ and $s_0=0$. In round $i$, form the candidates of Lemma~\ref{lem:lists} with input $x_{i-1}$. Let $z_i=\wh\Phi(x_{i-1})$ be their mean. Choose a list with the smallest inner product against the accumulated error, breaking ties by enumeration order,
\begin{equation}\label{eq:choose}
 x_i\in\underset{v\ \mathrm{candidate}}{\operatorname{arg\,min}}\langle s_{i-1},v\rangle_\alpha ,
 \qquad s_i=s_{i-1}+x_i-z_i.
\end{equation}
After $M$ rounds store the mean of the \emph{inputs} to the rounds,
\[
 \wh F_\alpha=\frac{x_0+x_1+\cdots+x_{M-1}}{M}.
\]
At the root, average over the $2d$ initial orders and evaluate on the initial frozen set.

\begin{lemma}\label{lem:greedy}
The residual $D_\alpha(S)=\norm{\wh F_\alpha(S)-\wh\Phi(\wh F_\alpha)(S)}_1$ satisfies
\[
 \E\bigl[\one_{\{\text{reach }\alpha\}}D_\alpha(S)^2\bigr]
 \le 9q_\alpha N/M .
\]
\end{lemma}
\begin{proof}
The minimum in~\eqref{eq:choose} is at most the weighted average, so $\langle s_{i-1},x_i-z_i\rangle_\alpha\le0$. Hence
\[
 \norm{s_i}_\alpha^2\le\norm{s_{i-1}}_\alpha^2+\norm{x_i-z_i}_\alpha^2
 \le\norm{s_{i-1}}_\alpha^2+4q_\alpha.
\]
It follows that $\norm{s_M}_\alpha\le2\sqrt{Mq_\alpha}$.

Since $\wh\Phi$ is affine, the average of the targets $z_i$ is $\wh\Phi(\wh F_\alpha)$. Each output except the last is the next input, so
\begin{equation}\label{eq:cancel}
 M\bigl(\wh F_\alpha-\wh\Phi(\wh F_\alpha)\bigr)
 =\sum_{i=1}^M(x_{i-1}-z_i)=s_M+x_0-x_M .
\end{equation}
As $x_0=0$ and $\norm{x_M}_\alpha\le\sqrt{q_\alpha}$, the norm of the right side is at most $3\sqrt{Mq_\alpha}$. Divide by $M$ and use $\norm u_1\le\sqrt N\norm u_2$ on each history.
\end{proof}

\subsection{Computing the inner products}\label{sec:inner}

Yin and Zhang~\cite[Section~2.2]{YZ} compute inner products conditional on the endpoint by a forward pass along a Markov chain. We use the same idea with unnormalized probabilities. For first-hit lists the calculation reduces to avoiding a set of labels.

In~\eqref{eq:choose}, the vector $s_{i-1}$ is a linear combination of lists with known coefficients. We only need inner products of pairs of lists. Such a pair contributes only when both lists first hit the same slot $g$. Let $B$ be the union of the labels preceding $g$ in either list, and let $f_g$ be its label. Define $A_\alpha(B)$ as the probability of reaching $\alpha$ with $S\cap B=\varnothing$. The contribution of $g$ is the product of its two signs times
\begin{equation}\label{eq:avoid}
 A_\alpha(B)-A_\alpha(B\cup\{f_g\}).
\end{equation}
If the initial set meets $B$, then $A_\alpha(B)=0$. Otherwise we propagate the probability of avoiding $B$ from visit to visit, keeping only the incoming slot.

\paragraph{Counting the cuts.}
Fix a direction and a departure slot $j$. How many cuts allow the walk to reach and cross $j$ without scanning a forbidden label? Starting at $j$, count backwards to the first forbidden slot, including $j$ but excluding that forbidden slot. The count is zero for forbidden $j$ and $d$ if the circle has no forbidden slot. Each of these consecutive allowed slots gives exactly one possible starting point.

Reading the circle twice, reset the count to zero at a forbidden slot and otherwise increment it up to $d$. The second traversal gives all $d$ counts. For each incoming slot propagate its mass to the opposite ends of the real departures, using both directions and dividing the counts by $2d^2$, the number of equiprobable choices of cut, direction and departure. A dummy departure contributes nothing to the next visit. At the visit of $\alpha$ the cut and direction are prescribed. If the slots strictly before $\alpha$ avoid $B$, then $k$ of the $2d^2$ choices reach this scan. Otherwise none do. This computes $A_\alpha(B)$ in $O(TNd)$ arithmetic operations.

\section{From local residuals to the root}\label{sec:prop}

Fix an edge~$e$ to insert. Write~$\eta=\norm{\wh F_\alpha(S)-F(v,P,S)}_1$ for the error at a scan and~$\eta_L,\eta_R$ for the child errors, averaging over the new order after a crossing. Set~$\eta_R=0$ on a stop. Applying Lemma~\ref{lem:scan} with~$Y=\wh F_\alpha(S)$ fixed as we vary the children gives
\begin{equation}\label{eq:prop}
 (1+p)\eta\le D_\alpha(S)+\frac{k-1}{k}\eta_L+\frac1k \eta_R\,.
\end{equation}
The two coefficients on the right are the pass and take probabilities. Dividing by $1+p$ and following the walk up to its first stop or the visit limit thus expresses the error bound as an average over paths. A residual is multiplied by all the factors $1/(1+p)$ through its own scan.

\paragraph{Two effects of the scan order.}
For ferromagnets all correlations are nonnegative by expansion of the spin products, so~$p\ge0$. With mixed signs, division by~$1+p$ amplifies the error precisely when~$t_f$ and~$C_{D-f}(v,y)$ have opposite signs at a present edge~$f=vy$. We therefore set
\[
 W=\prod_{\text{scans with }p<0}\frac1{1+p}.
\]
We take the product up to the first stop or visit $T$. It bounds the multiplier of every residual, even halfway through a visit.

\begin{lemma}\label{lem:moment}
With independent uniform choices of the cut and direction at each visit,
$\E W^{3/2}\le 64$.
\end{lemma}

Section~\ref{sec:moment} proves this estimate by averaging over the cuts. Reversing the order gives a second useful bound. Let $E_T$ be the event that the recursion continues beyond visit $T$.

\begin{lemma}\label{lem:tail}
For every $T\ge1$, $\Prob(E_T)\le 2^{n-T}$.
\end{lemma}
\begin{proof}
Condition on the departure slots of the entire walk. A dummy, an initially frozen edge or a repeated edge prevents survival. For any remaining path the scan orders are still independent because the departures were chosen independently of them.

Suppose the path leaves $v$ and later returns. The slot of the next arrival at $v$ must come after the departure slot in the order used on leaving $v$, or its edge will already be frozen. These are distinct slots among the $d$ being scanned. Pairing each order with its reversal makes this comparison fair. All but the last departure from each vertex require such a comparison, giving at least $T-n$ independent tests.
\end{proof}

\paragraph{Stopping the error estimate.}
Write $L_0=Td$ for the maximum number of scans and $\mathcal R$ for the sum of the residuals $D_\alpha(S)$ up to termination or visit $T$. Including scans after the stopping rule can only increase the sum of squares. Cauchy--Schwarz and Lemma~\ref{lem:greedy} therefore give
\begin{equation}\label{eq:sumsq}
 \E\mathcal R^2\le L_0\,\E\sum_{\text{entire walk}} D_\alpha(S)^2
 \le L_0\sum_\alpha 9q_\alpha N/M
 \le 9L_0^2 N/M ,
\end{equation}
since $\sum_\alpha q_\alpha$ is the expected number of scans in the entire walk.

We can stop expanding~\eqref{eq:prop} as soon as the running sum of residuals reaches one. At that scan, before charging its residual, use~$\eta\le2$ since both vectors lie in the unit ball. The preceding residuals sum to less than one, so together with this last error they cost at most $3W$. If the sum never reaches one, the residuals cost at most $W\mathcal R$, and a child beyond the table costs at most $W$ since it is replaced by zero. The algorithm need not detect when the sum reaches one.

Let~$\eta_{\rm root}$ be the error after averaging the root orders. Since $\min(\mathcal R,1)^3\le\mathcal R^2$, we can use~\eqref{eq:sumsq} to bound the third moment of the truncated sum. H\"older's inequality with exponents $3/2$ and $3$ and Lemmas~\ref{lem:moment} and~\ref{lem:tail} give
\begin{align}
 \eta_{\rm root}
 &\le \E\bigl[W\bigl(3\min(\mathcal R,1)+\one_{E_T}\bigr)\bigr]\notag\\
 &\le 16\left(3\sqrt[3]{9L_0^2N/M}+\sqrt[3]{2^{n-T}}\right).
 \label{eq:root}
\end{align}
The first term comes from the residuals and the second from the cutoff. We choose $M$ and $T$ in Section~\ref{sec:cost} to make both small for each edge.

\section{Bounding the amplification for mixed signs}\label{sec:moment}

We prove Lemma~\ref{lem:moment}. The factor $1/(1+p)$ can exceed one. When it does, the two projections in~\eqref{eq:map} also remove coordinates. We measure the size of these coordinates in a comparison model with positive interactions. Their contribution can be too small at the beginning of a visit. The choice of a uniform cut lets us compensate for those early scans with later ones.

\subsection{The mass removed in a scan}

Use a superscript $+$ for the model with $t_e=1/d$ on every remaining edge. For $f=vy$ present put $a=C^+_{D-f}(v,y)/d$, and for a frozen $f$ put $a=0$. Then $|p|\le a\le1/d$. To see this, on any fixed graph take independent spins $\sigma,\tau$ from the positive and original models, respectively, and condition on $\xi_x=\sigma_x\tau_x$ at all vertices. Each edge $uw$ in the conditional law of $\sigma$ contributes
\[
 (1+\sigma_u\sigma_w/d)(1+t_{uw}\xi_u\xi_w\sigma_u\sigma_w).
\]
Both the constant term and the coefficient of $\sigma_u\sigma_w$ are nonnegative. Thus $\E[\sigma_v\sigma_y\mid\xi]\ge0$ by expansion. Multiplying by $1\pm\xi_v\xi_y$ and averaging gives $C^+(v,y)\pm C(v,y)\ge0$.

Let $B=\norm{F^+}_1$, and write $B_L,B_R$ for the corresponding child masses before projection, with $B_R=1$ at a stop. All are at most one by Lemma~\ref{lem:scan}. At position $i$ of a visit there are $i=|P|$ marked slots and $k=d+1-i$ unmarked slots. We claim
\begin{equation}\label{eq:mass}
 (k-1)B_L+B_R=k(1+a)B+(k+2i)a.
\end{equation}
Indeed, summing~\eqref{eq:del} in the positive model over the old visible slots gives $k(1+a)B$. In $(k-1)B_L$ the extra slot $h$ contributes $da$. In $B_R$ the $i+1$ extra slots in $P'$ each contribute $a$. Their total is $(d+i+1)a=(k+2i)a$. For $k=1$ we have $a=0$. For a frozen label, $B_R=1$ supplies exactly the mass of the selected slot in $kB$.

Set
\[
 A=(1-3a/2)^{-1},\qquad V=64-63B .
\]
Convexity gives $(1-a)^{3/2}\ge1-3a/2>0$, so $A\ge(1+p)^{-3/2}$ and $A\ge1$. The potential $V$ ranges from $1$ to $64$. It decreases as the mass $B$ grows. We will bound the expected product of the factors $A$ over a visit by tracking the change in $V$.

Let $V_L,V_R$ be the corresponding child potentials. Substituting~\eqref{eq:mass} and using $B\ge0$ and $V\le64$ gives
\begin{align*}
 kV-A\bigl((k-1)V_L+V_R\bigr)
 &=Aa\left(63(k+2i)+63kB-\tfrac32 kV\right)\\
 &\ge Aa(126i-33k)=159\Delta\,Aa\left(\frac i\Delta-\lambda\right),
 \qquad \lambda=\frac{11}{53}.
\end{align*}
Thus positions before $\lambda\Delta$ may incur a loss. We will compare this threshold with the mean position at which a pair of slots first appears.

Fix the order, follow successive passes and index the quantities at each position by $i$. Put $Q_0=1$ and $Q_i=A_1\cdots A_i$. Multiply the last inequality by $Q_{i-1}$ and sum over $i$. The pass terms cancel because $k_i-1=k_{i+1}$. The take position $I$ is uniform, so with $V'$ denoting the potential just after the take we have
\begin{equation}\label{eq:visit}
 d\bigl(V_{\rm in}-\E_I[Q_I V']\bigr)
 \ge 159\Delta\sum_{i=1}^d Q_i a_i\left(\frac i\Delta-\lambda\right).
\end{equation}

\subsection{A weight for each pair of slots}

The numbers $a_i$ depend on the order. To average~\eqref{eq:visit} we compare them to weights that can be assigned before choosing the order. Remove all edges at $v$ to obtain $D_*$. To each pair of edges $vy,vz$ present at the start of the visit give weight $C^+_{D_*}(y,z)/d^2$. Assign this weight to the earlier slot in the pair and write $w_i$ for the total at position $i$. For $x=i/\Delta$ we claim
\begin{equation}\label{eq:pair}
 \left(1-\frac{(1-x)^2}2\right)w_i\le a_i\le w_i\le\frac{d-i}{d^2}\le\frac1\Delta .
\end{equation}

The last two bounds follow by counting later slots. A frozen slot has $a_i=w_i=0$. Otherwise let $vy$ be the edge at position $i$ and $H$ the graph just after deleting it. The neighbors of $v$ in $H$ are exactly the vertices $z$ paired with $y$ at this position. We need to compare
\[
 d a_i=C^+_H(v,y)
 \quad\text{and}\quad
 d w_i=\frac1d\sum_{vz\in E(H)} C^+_{D_*}(y,z).
\]

The upper bound is a form of the correlation inequality of Simon~\cite{Simon} and Lieb~\cite{Lieb}. In the boundary sum of Duminil-Copin and Tassion~\cite[Lemma~2.7]{DCT}, take the side containing $y$ to be all vertices except $v$. The crossing edges then have weight $1/d$, and the correlation on the $y$ side is $C^+_{D_*}(y,z)$. We give a direct proof for our finite graph that also yields the lower bound.

Expand the edge factors. An edge set $J$ has weight $d^{-|J|}$, and spin averaging retains only sets with all degrees even in $\mathcal Z_H^+$. In $\mathcal Z_H^+ C^+_H(v,y)$ the odd vertices must be exactly $v,y$.

\paragraph{Upper bound.}
Take such a set $J$ in $H$ and an even set $J_*$ in $D_*$. Their symmetric difference contains a simple path from $v$ to $y$. Choose one by a fixed rule depending only on that difference. Its first edge $vz$ belongs to $J$. Remove $vz$ and exchange membership in $J,J_*$ along the rest of the path. This leaves an even set in $H$ and a set with odd vertices $z,y$ in $D_*$. The latter uses no edge at $v$ since the path is simple. Given $z$, restoring $vz$ to the symmetric difference recovers the path and hence the original pair. The original weight was $1/d$ times the new weight. Summing and dividing by $\mathcal Z_H^+\mathcal Z_{D_*}^+$ gives $a_i\le w_i$.

\paragraph{Lower bound.}
Keep only the sets $J$ using a single edge $vz$ at $v$. Removing it leaves precisely the sets with odd vertices $z,y$ in $D_*$. Thus $a_i\ge w_i \mathcal Z_{D_*}^+/\mathcal Z_H^+$. By the insertion identity~\eqref{eq:insert} and the upper bound just proved,
\[
 \frac{\mathcal Z_{D_*}^+}{\mathcal Z_H^+}
 =\prod_{j>i}(1+a_j)^{-1}
 \ge 1-\sum_{j>i}a_j
 \ge 1-\frac{(d-i)^2}{2d^2}
 \ge 1-\frac{(1-x)^2}{2}.
\]

\subsection{Averaging the starting position}

Fix a direction. A pair of slots divides the circle into arcs of lengths $r$ and $d-r$. For cuts on the first arc, the earlier position takes the values $1,\ldots,r$ once each. The other arc gives $1,\ldots,d-r$. Thus the mean earlier position is
\begin{equation}\label{eq:cut}
 \frac{r(r+1)+(d-r)(d-r+1)}{2d}\ge\frac d4+\frac12\ge\frac\Delta4 .
\end{equation}
The distance between $\lambda$ and $1/4$ allows us to replace $Q_i a_i$ by $w_i$. More precisely, for $x=i/\Delta$ we claim
\begin{equation}\label{eq:move}
 (x-\lambda)Q_i a_i\ge (x-1/4)w_i .
\end{equation}
For $x\ge\lambda$, use $Q_i\ge1$ and the lower bound in~\eqref{eq:pair}. The loss in the coefficient of $w_i$ is at most
\[
 \tfrac12 (x-\lambda)(1-x)^2
 \le \tfrac{2}{27}(1-\lambda)^3 < \tfrac14-\lambda ,
\]
where the maximum occurs at $x=\lambda+(1-\lambda)/3$.

For $x<\lambda$, use $a_i\le w_i$ and
\[
 Q_i^{-1}=\prod_{j\le i}(1-3a_j/2)\ge 1-\tfrac32\sum_{j\le i}a_j
 \ge 1-\tfrac32x>0.
\]
Then~\eqref{eq:move} follows from $(1/4-x)(1-3x/2)\ge\lambda-x$, since
$\tfrac32x(1/4-x)\le 3/128<1/4-\lambda$.

Sum~\eqref{eq:move} over the positions. Each pair contributes its fixed weight times its earlier position divided by $\Delta$, less one quarter of the weight. Its expectation is nonnegative by~\eqref{eq:cut}. Hence~\eqref{eq:visit} gives $\E[Q_I V']\le V_{\rm in}$ conditional on every history up to the visit. After a frozen take hold the potential at one and set all further factors to one. Iterating over visits gives
\[
 \E W^{3/2}\le\E\prod_{\rm scans}A\le V_{\rm start}\le64.
 \tag*{\qedsymbol}
\]

\section{Proof of Theorem~\ref{thm:main}}\label{sec:cost}

Write $X=2+n/\eps$. We can cap $\Delta$ at $\max(3,n-1)$, since this can only enlarge the permitted interval. Hence $d=O(X)$ and $N,m=O(X^2)$. After a linear scan of the input we charge bit costs for random access with $O(\log X)$-bit addresses.

\paragraph{Input precision.}
For a positive integer $a$ let $\ell(a)$ be its binary length. If $\eps=a/b$, put $\tau=2^{\ell(a)-\ell(b)-1}$, so $\eps/4<\tau\le\eps$. Retain the leading
$\lceil\log_2(32(m+1)/\tau)\rceil$ bits of each numerator and denominator of an edge weight, setting subsequent bits to zero. Cancel common powers of two and clip to the permitted interval. Each integer loses at most a fraction $\tau/(16(m+1))$ of its value, so each $\log\beta_e$ changes by at most $\tau/(4(m+1))$. Write $\beta'$ for the rounded weights. The logarithm of each configuration weight changes by less than $\tau/4$, so $|\log Z_G(\beta')-\log Z_G(\beta)|<\tau/4$. Since $1/3\le\beta_e\le3$, the two original lengths differ by at most two bits, leaving $O(\log X)$ bits after cancellation. This requires linear input processing. Use $\beta'$ throughout the computation, including the prefactor in~\eqref{eq:insert}.

\paragraph{One ratio per edge.}
Insert the edges in any fixed order. Each root query freezes all edges yet to be inserted, including the current edge $e$, and marks one slot of $e$. For every query take
\[
 u=\frac{\tau}{512(m+1)},\qquad
 T=n+3\left\lceil\log_2(1/u)\right\rceil,\qquad
 L_0=Td,\qquad
 M=\left\lceil 9NL_0^2/u^3\right\rceil.
\]
Both cube roots in~\eqref{eq:root} are at most $u$, so the root error is at most $64u$. The insertion ratio $1+d t_e F_b$ changes by at most this much because $|d t_e|\le1$. The true ratio lies in $[1/2,3/2]$. Clip the estimate to this interval, where the logarithm is $2$-Lipschitz. Multiplying all $m$ ratios gives logarithmic error at most $128mu<\tau/4$.

Restore the prefactor in~\eqref{eq:insert}. Including the rounding of the input, the total logarithmic error is at most $\tau/2$. This implies relative error at most $\eps$ since $\exp(\eps/2)\le1+\eps$ for $0<\eps<1$.

\paragraph{Running time.}
We have $T,d=O(X)$ and $N,m,L_0,u^{-1}=O(X^2)$, so $M=O(X^{12})$. We count three factors.
\begin{enumerate}
\item \emph{Table entries.}
For each edge, specify the visit number, the incoming slot, one of the $2d$ orders and the scan position. This gives $O(mTNd^2)=O(X^7)$ entries altogether.

\item \emph{Inner products per entry.}
Only the pass depends on the current input list. The take gives $O(dM)$ candidates once and each round adds $O(M)$ pass candidates. Thus all $M$ rounds together use $O(dM+M^2)=O(M^2)$ lists. To evaluate~\eqref{eq:choose}, expand $s_{i-1}$ in these lists. Direct summation for $O(dM)$ candidates in each of $M$ rounds costs $O(M\cdot dM\cdot M^2)=O(X^{49})$ inner products and scalar operations.

\item \emph{Bit cost per inner product.}
Equation~\eqref{eq:avoid} requires at most $2N$ avoidance probabilities. Each takes $O(TNd)$ updates. Count choices as integers, with common denominator $(2d^2)^T$ obtained by allowing arbitrary choices after the target visit. Each update adds counts or multiplies one by an integer at most $2d^2$. With $O(T\log d)=O(X\log X)$ bits per count, ordinary arithmetic takes $O(X\log^2 X)=O(X^2)$ bit operations per update. Each inner product therefore costs $O(N\cdot TNd\cdot X^2)=O(X^8)$.
\end{enumerate}

At a given entry the mixture coefficients in every round have denominator dividing $2kdM$ times the denominator of $t_f$, taken as one for a dummy. The input to a round is a single list, so these denominators do not multiply across rounds. After clearing denominators the comparisons use $O(X\log X)$-bit integers. A scalar operation and the construction of a list both cost less than the allowance for an inner product.

Averaging the root entries gives coordinates with denominator dividing $2dM$. The final product, including the power of two in~\eqref{eq:insert}, uses $O(n+(m+1)\log X)$ bits. Its cost is absorbed by the table computation. After the input scan, the bit cost is
\[
 O(X^7\cdot X^{49}\cdot X^8)=O\bigl((n/\eps)^{64}\bigr).
 \tag*{\qedsymbol}
\]

\end{document}